\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\usepackage{enumitem}
\usepackage{pdfpages} 

\newtheorem{theorem}{Theorem}[section]
\newtheorem{definition}[theorem]{Definition}
\newtheorem{corollary}[theorem]{Corollary}

\title{\textbf{A Jordan Curve Theoretic Reduction of Planar Maps to Concentric Annuli}}
\author{Zoushanzhong \\ Email: zoushanzhong@foxmail.com}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a topological reduction of planar maps based on the Jordan Curve Theorem. We prove that by connecting the interior endpoints of the common boundary segments of adjacent regions, a unique simple closed inner ring is formed. By the Jordan Curve Theorem, this inner ring strictly separates the map into an outer annulus and an interior submap. Applying this construction recursively, any finite planar map can be homeomorphically reduced to a sequence of concentric annuli. This standardized topological structure provides a unified geometric perspective for planar graph embeddings and related combinatorial problems.
\end{abstract}

\vspace{0.5cm}
\noindent\textbf{Keywords:} Jordan Curve Theorem; planar map; topological reduction; concentric annuli \\
\noindent\textbf{MSC:} 54F15, 05C10

\section{Introduction}

In the intersection of topology and graph theory, the structural analysis of planar graphs is a fundamental subject. The classical Jordan Curve Theorem states that any simple closed curve in the plane uniquely divides the plane into an interior and an exterior connected component. This theorem provides the most essential topological tool for understanding the boundaries and region partitions of planar maps.

However, for arbitrary complex planar maps composed of finitely many simply connected regions, their global adjacency structures often lack an intuitive standardized form. This paper is devoted to providing a universal topological reduction method for planar maps using the Jordan Curve Theorem.

The core construction of this paper is the ``unique inner ring.'' By extracting the interior endpoints of the common boundary segments of adjacent regions and connecting them in cyclic order, we construct a simple closed curve without self-intersections. Based on the Jordan Curve Theorem, this inner ring strictly separates the outer-layer regions from the interior map. By recursively applying this operation to the interior map, we prove that any finite planar map can be stepwise reduced to a nested structure of finitely many concentric annuli.

The significance of this topological reduction lies in the fact that it reduces the originally intricate global adjacency relations of a planar map into local adjacency relations between layers. This not only provides a standardized geometric framework for studying the embedding properties of planar graphs but also lays the foundation for subsequently addressing planar graph coloring and duality problems (such as the analysis of double-cycle structures).

\section{Definitions}

\begin{definition}[Region and hole]
A region is a simply connected closed subset of the plane whose boundary consists of finitely many line segments (see Fig. 1). If the interior of a closed boundary contains a blank part that belongs to no region (see Fig. 2, Fig. 3, and Fig. 4), it is called a hole. A hole does not participate in coloring. If a hole contains an independent map (see Fig. 3), that map is treated as a map inside the inner ring and handled recursively.
\end{definition}

\begin{definition}[Adjacency]
Two regions are adjacent if and only if they share a non-degenerate boundary segment (see Fig. 5, segment AB). Sharing only a point is not adjacency (see Fig. 6, point C).
\end{definition}

\begin{definition}[Concentric annular map]
A map consisting of finitely many concentric annuli, each divided into segments by boundary, with adjacent layers adjacent along arcs on the common circle (see Fig. 7).
\end{definition}

\section{Unique Inner Ring}

\begin{theorem}[Uniqueness of the inner ring]
Let the outer-layer regions be \(A_1, A_2, \ldots, A_m\) in cyclic order. Adjacent regions \(A_i\) and \(A_{i+1}\) share a common boundary segment; let \(P_j\) be its interior endpoint. Connecting \(P_1 \to P_2 \to \cdots \to P_n \to P_1\) gives a closed inner ring (see Fig. 7). This inner ring is unique and separates the outer layer from the interior map (Jordan Curve Theorem).
\end{theorem}

\begin{proof}
Each region is simply connected, adjacent regions share a unique common boundary segment, and the interior endpoint of each common boundary segment is unique. The path from \(P_j\) along the boundary of \(A_{i+1}\) to \(P_{j+1}\) is unique. Connecting all interior endpoints in cyclic order gives a closed curve. Hence the inner ring exists uniquely.
\end{proof}

\begin{corollary}[Layer-by-layer reduction]
Since the Jordan Curve Theorem guarantees the topological validity of the interior region of the first inner ring, if the interior of the first inner ring still contains a map, repeat Theorem 3.1 to obtain the second inner ring. Since the number of regions is finite, the process stops at a central region. Hence every planar map is reduced to finitely many concentric annuli. The present paper considers only maps for which the inner ring is unique; graphics failing this condition are outside the scope of the present discussion.
\end{corollary}

\section{Conclusion}

The concentric annular reduction proved in this paper provides a unified geometric framework for planar maps. Every planar map (under Definitions 2.1--2.3) can be reduced layer by layer to concentric annuli. This structure can be applied to subsequent coloring problems: if the double cycle formed by two adjacent layers is 4-colorable, then the whole map is 4-colorable. This will be presented in future work.

\vspace{1cm}
\noindent\textbf{Declaration:}
\begin{enumerate}
    \item The authors declare that there are no conflicts of interest regarding the publication of this paper.
    \item All references cited in this paper are from publicly available online sources.
\end{enumerate}

\includepdf[pages=-]{fig.pdf}

\end{document}